\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ocal}{\mathcal O}
\title{A Quadratic Counterexample to Field Generation by Cyclotomic Hecke Values}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit totally odd primitive ray class character over $\Q(\sqrt5)$ that answers Questions JLS and JLS$'$ in Kwon and Sun's formulation in the negative. A coefficient-field automorphism inverts an order-five component of the character and agrees there with the action of the nontrivial automorphism of the base field. It fixes every cyclotomically twisted critical value and every norm-average coefficient but does not fix the original character. The corresponding field defects have degree two for all sufficiently deep primitive cyclotomic twists and, in the norm-average question, already without a twist.
\end{abstract}

\section{The statement}
For a finite-order Hecke character $\eta$ of a totally real field $K$, extend $\eta$ by zero on integral ideals not prime to its finite conductor. Define
\[
 c_\eta(m)=\sum_{\mathrm N\mathfrak a=m}\eta(\mathfrak a),
 \qquad c'_\eta=(c_\eta(m))_{(m,p)=1}.
\]
The fields generated by characters mean the fields generated by their values. A cyclotomic character in this note is pulled back by the norm from a finite-order Dirichlet character of $p$-power conductor. We use the two questions as stated in Kwon--Sun \cite[pp.~2, 13, 18]{ks}.

\begin{theorem}
There is a totally odd primitive Hecke character $\eta$ of $K=\Q(\sqrt5)$ of finite conductor prime to $p=3$, with $\Q(\eta)=\Q(\mu_{90})$, such that for $F=\Q(\mu_{18})$ and every totally even cyclotomic twist $\chi$,
\[
 F(L_K(0,\eta\chi))\subsetneq F(\eta,\chi).
\]
For all sufficiently deep primitive such $\chi$ the index is two. Also $[\Q(\eta):\Q(c'_\eta)]=2$. Here the $3$-power part of the roots of unity in $\Q(\eta)$ is exactly $\mu_9$, so $F$ is the prescribed coefficient field with $n_0=2$.
\end{theorem}

\section{Construction and invariance}
Put $\varepsilon=(1+\sqrt5)/2$ and fix a primitive fifth root of unity $\zeta_5$. The norm bound for an ideal class in a real quadratic field is $\sqrt{|\operatorname{disc}(K)|}/2$; this is $\sqrt5/2<2$, so the class group is trivial. The unit group is generated by $-1$ and $\varepsilon$. For the latter assertion, if a unit had absolute value in $(1,\varepsilon)$ at the chosen real embedding, change its sign to make it positive there. Its trace would be either $v+1/v$ or $v-1/v$ with $1<v<\varepsilon$, hence in $(2,\sqrt5)$ or $(0,1)$, respectively. Both intervals contain no integer. Dirichlet's unit theorem now gives the claim.

Both $11$ and $31$ split in $K$. Identify the two residual images of $\varepsilon$ respectively with $(4,8)$ and $(13,19)$. These are the distinct solutions to $x^2-x-1=0$ in the indicated fields. On $(\Ocal_K/(11\cdot31)\Ocal_K)^\times$, take the product of characters on the ratio of the two entries above each rational prime, with $2\mapsto\zeta_5^2$ at $11$ and $3\mapsto\zeta_5$ at $31$. The integers $2$ and $3$ generate the respective residue multiplicative groups. The images of $\varepsilon$ are $(2^2,2^3)$ and $(3^{11},3^4)$; hence its value is
\[
 \zeta_5^{2(2-3)+(11-4)}=1.
\]
The value on $-1$ is also one. The ordinary ray-class exact sequence therefore gives a character $\beta$ of order five (trivial on the two real sign components). Its local component is nontrivial at each of the four primes. If $\tau$ is the nontrivial automorphism of $K/\Q$, it swaps the entries in each pair, so $\beta^\tau=\beta^{-1}$.

Take the Dirichlet character $\theta$ modulo $19$ which sends the generator $2$ to a primitive eighteenth root of unity. It is odd since $2^9\equiv-1\bmod19$. Its norm pullback to $K$ has order $18$: the cyclotomic field of conductor $19$ and $K$ have trivial intersection, for instance because $K$ is ramified at $5$. The norm pullback has sign $-1$ at each real place. Put $\eta=(\theta\circ\mathrm N_{K/\Q})\beta$ and take its minimal conductor. This gives a primitive, totally odd character of order $90$ and conductor prime to $3$; no condition of being induced from $\Q$ is imposed on $\beta$.

The field $F(\eta,\chi)$ admits an automorphism $\sigma$ which fixes all roots of unity of order dividing $2\cdot 3^\infty$ that it contains and inverts $\zeta_5$. This is the Chinese remainder theorem in cyclotomic fields: the orders of $\chi$ have prime factors only $2,3$. Then $\eta^\sigma=\eta^\tau\ne\eta$, while $\chi^\sigma=\chi^\tau=\chi$. The latter equality for the base-field action is because $\chi$ is a norm pullback. The substitution $\mathfrak a\mapsto\tau\mathfrak a$ permutes ideals with any given norm and respects the conductor of the conjugate character. It gives
\[
 c_{\eta^\tau}(m)=c_\eta(m),\qquad
 L_K(s,(\eta\chi)^\tau)=L_K(s,\eta\chi).
\]
The latter identity first holds in the half-plane of absolute convergence and then by continuation. The usual algebraicity and coefficient Galois equivariance of the critical ray-class value (in particular the reciprocity used in \cite[(8)]{ks}) give $\sigma(L_K(0,\eta\chi))=L_K(0,\eta\chi)$. Thus the two fields in the first assertion are different. Applying the same automorphism on $\Q(\eta)$ proves that $\Q(c'_\eta)$ is proper.

\section{Exact degree and comparison}
For the degree bound on the norm-average field, consider the finite-image representation
$V=\operatorname{Ind}_{G_K}^{G_\Q}\eta$ using the class-field-theoretic realization of $\eta$. At a rational prime unramified in $V$, its trace is the coefficient at that prime of the Hecke series; this is the usual induced Euler factor, or follows by the two cosets of $G_K$. By Chebotarev, such primes outside any prescribed finite set meet every conjugacy class of a finite quotient through which $V$ factors. Hence any coefficient automorphism fixing $c'_\eta$ preserves the character of $V$. Restricting back to $G_K$ gives $\eta\oplus\eta^\tau$, which is a sum of distinct one-dimensional characters. An automorphism fixing the induced character can therefore send $\eta$ to at most these two characters. It is determined by that image because the values of $\eta$ generate $\Q(\eta)$. This proves index at most two; the automorphism above shows the index is exactly two.

For sufficiently deep primitive $\chi$, Kwon--Sun \cite[Theorem 1.4, equivalently Theorem 3.7]{ks} gives
\[
 F(L_K(0,\eta\chi))=F(c'_\eta,\chi).
\]
The theorem applies because the base is quadratic, hence solvable, and $3$ does not divide the norm of the finite conductor of $\eta$. The preceding degree bound remains valid after adjoining $F(\chi)$, and the same $\sigma$ still acts nontrivially. This proves the first index statement. The strict inequality itself did not require the field-generation theorem and holds for shallow twists also. There is no conflict with the theorem of Kwon and Sun: the two proposed equalities use the full ray-class character field, whereas their theorem uses norm-average coefficients.

\noindent AI assistance was used.
\end{document}